\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathcal E}
\newcommand{\Zs}{\mathcal Z}
\newcommand{\I}{\mathcal I}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\R}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\om}{\widehat\omega}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\PV}{\operatorname{PV}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\la}{\lambda}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\uses}[1]{\par\noindent\textit{Inputs.} #1\par}
\title{The central eigenvalues of weighted Cauchy matrices\\with one free interval}
\author{Sultan Zhanakhmetov}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a proof of a fixed-mass version of the one-interval conjecture
in \cite[Section 11]{Z19}. The proof does not use the spectral asymptotics of that preprint. For midpoint samples of an analytic increasing map,
the eigenvalue at index $k=qn+O(1)$ has a half-index shift and a
prefactor $2\pi$ in the quadrature normalization. A positive diagonal
weight contributes its squared geometric mean in the unconstrained
equilibrium measure of the free interval. We pass to complementary
principal minors and replace their discrete sums by integrals. We use
loop equations for bounded sources and fix the absolute normalization
by comparison with a unitary ensemble. For the $O(2)$ gas on a compact
positive interval with a regular one-cut equilibrium, two soft edges and
a strict exterior gap, we obtain the terms $\ell\log(2\pi)-\tfrac1{12}\log\ell$
in the log partition function in our normalization. The ratio of neighboring
coefficients then determines an individual eigenvalue. A concavity criterion verifies the
hypotheses for shifted linear, exponential and integer power grids
at every fixed interior mass.
\end{abstract}
\noindent\textbf{Keywords.} Cauchy matrices, Hilbert matrix, constrained
equilibrium, eigenvalue asymptotics, $O(2)$ matrix model, loop equations.

\section{Statement and conventions}
We retain $H_{n,\alpha}$ and decreasing eigenvalue order from
\cite{Z16,Z18,Z19}. In this paper $k$ starts at one and nodes start at zero.
Let $0<q<1$ be fixed. We impose the following assumptions.

\paragraph{(G) Grid.}
$\ph$ is real analytic on a neighborhood of $[0,1]$, with $\ph(0)\ge0$
and $\ph'>0$ on $(0,1]$. We assume the grid bounds of \cite{Z19},
for $s,t\in(0,1)$, $s\ne t$,
\[
 \ph(t)\ge ct^{\delta_0},\qquad
 \frac{|\ph(s)-\ph(t)|}{\ph(s)+\ph(t)}\ge c|s-t|,\qquad
 \frac{\ph'(s)}{|\ph(s)-\ph(t)|}\le C/|s-t|.
\]
Here $\delta_0\ge1$. Put
\[
 t_i=(i+1/2)/n,\quad x_i=\ph(t_i),\quad w_i=\ph'(t_i)/n,\quad
 C_n=(1/(x_i+x_j)),\quad
 \B_n=(\sqrt{w_iw_j}/(x_i+x_j)).
\]
Use $K_*(x,y)=2\log((x+y)/|x-y|)$ for positive arguments,
$K(s,t)=K_*(\ph(s),\ph(t))$, and $\E$ for the double integral of the
appropriate kernel against two measures, writing $\E(\xi)=\E(\xi,\xi)$.
For $0\le v\le1$, minimize $\E(\rho)$ among densities of mass $v$
between zero and one on $[0,1]$. Denote the minimizer by $\rho_v$ and put
\[
 U_v=K\rho_v,\quad S_\ph(v)=\max U_v,\quad
 F_v=\supp((1-\rho_v)\dd t),\qquad \eta_d=1-\rho_{1-d}.
\]
Throughout we identify densities with their measures when integrating.

\paragraph{(F) Regular free interval.}
For $v$ near $q$, $F_v=[l(v),u(v)]\Subset(0,1)$ with endpoints continuous in $v$.
On this interval $1-\rho_v$ is strictly below one and equals a positive
smooth factor times $\sqrt{(t-l(v))(u(v)-t)}$, including the one-sided
extensions of the factor. We require no analytic dependence on $v$.
Set $x_-=\ph(l(q))$, $x_+=\ph(u(q))$. Define $\omega_q$ on $F_q$ by
\begin{equation}\label{omega}
 \om=\ph_*\omega_q,\qquad
 \dd\om(x)=\frac{c_q\dd x}{\sqrt{(x^2-x_-^2)(x_+^2-x^2)}},
 \qquad \om([x_-,x_+])=1 .
\end{equation}

\paragraph{(W) Weight.}
Let $\chi(t)>0$ be smooth on $(0,1)$, with $\chi(t_i)$ and its inverse
bounded by a fixed power of $n$ up to a constant. Thus smooth positive
weights on the closed interval are allowed. Write
$\Lambda_\chi=\operatorname{diag}(\chi(t_i))$.

The continuous normalization uses the matrix integral expansions of
\cite{BGunit,BGK}. No eigenvalue asymptotic from \cite{Z19} is assumed.

\begin{theorem}\label{main}
Under (G), (F) and (W), for every fixed $K_0<\infty$, uniformly
over integers $|k-qn|\le K_0$,
\begin{equation}\label{result}
 \la_k(\Lambda_\chi\B_n\Lambda_\chi)
 =2\pi\exp\left\{-nS_\ph((k-1/2)/n)+2\omega_q(\log\chi)\right\}(1+o(1)).
\end{equation}
\end{theorem}
\begin{corollary}\label{cases}
With the same grid and mass assumptions,
\[
 \la_k(\B_n)\sim2\pi e^{-nS_\ph((k-1/2)/n)},\qquad
 \la_k(C_n)\sim 2\pi n e^{-nS_\ph((k-1/2)/n)-\omega_q(\log\ph')}.
\]
\end{corollary}
Indeed $C_n=n\Lambda_\chi\B_n\Lambda_\chi$ for $\chi=(\ph')^{-1/2}$.
Analyticity gives at most a finite order zero of $\ph'$ at zero.
We do not assert uniformity as $q$ varies, a rate in \eqref{result},
or an extension to several intervals.

\begin{theorem}[A sufficient criterion]\label{criterion}
Under (G), if $V=U_1\circ\ph^{-1}$ is strictly concave in the physical
coordinate on $(\ph(0),\ph(1))$, then (F) holds at every $0<q<1$.
In particular this applies to $\ph(t)=a_0+t$ for $a_0\ge0$,
$\ph(t)=A_0 e^{\delta t}$ for $A_0,\delta>0$, and $\ph(t)=t^j$ for every positive
integer $j$. The criterion does not use any partition function expansion.
\end{theorem}

\begin{corollary}[Hilbert matrix]\label{hilb}
Write $S_{\id}$ for $S_\ph$ when $\ph(t)=t$. For every fixed
$0<q<1$ and $K_0<\infty$, uniformly over integers $|k-qn|\le K_0$,
\[ \la_k(H_{n,1})=2\pi e^{-nS_{\id}((k-1/2)/n)}(1+o(1)). \]
\end{corollary}
Indeed $\B_n=H_{n,1}$ on this grid, and (F) holds by
Theorem~\ref{criterion}. This recovers by a different proof the
leading term of \cite[Theorem 1.1]{Z19} at $\alpha=1$ for a fixed mass.

\subsection*{Results of independent use}
These results apply independently of the grid.
\begin{itemize}
\renewcommand{\labelitemi}{$\bullet$}
\setlength{\itemsep}{1pt}
\item Theorem~\ref{cal} gives the log partition function of the regular
one-cut $O(2)$ gas through the constant term with error $O(\ell^{-1})$.
It identifies the coefficients $\log(2\pi)$ and $-1/12$ of $\ell$ and
$\log\ell$ for the measure and factorial in Section~5.
\item Proposition~\ref{equiv} relates local geometric spacing of positive
eigenvalues to that of consecutive ratios of elementary symmetric
functions. The direction from eigenvalues to ratios requires a summable
tail bound.
\item Lemma~\ref{midpoint} bounds the relative error of midpoint
quadrature with an explicit constant.
\item Lemma~\ref{weight} relates the covariance of linear statistics
to the unconstrained equilibrium probability on the support.
\end{itemize}
These arguments use standard methods. The existence of the continuous
expansion in Theorem~\ref{cal} follows from \cite[Corollary 7.2]{BGK}.
We identify its growing terms by comparison with
\cite[Theorem 1.4]{BGunit}.

\subsection*{Notation and scope}
\begin{center}\small
\begin{tabular}{@{}p{.29\linewidth}p{.65\linewidth}@{}}
\toprule
Symbol&Meaning\\\midrule
$t_i,x_i,w_i$&Midpoint, physical node, quadrature weight\\
$q,d_*=1-q,\ell=n-k$&Fixed occupied fraction, reference hole fraction, actual hole count\\
$F_q,[x_-,x_+]$&Free interval in grid and physical coordinates\\
$\Omega,\mathcal X$&Closed neighborhoods of these intervals, $\mathcal X=\ph(\Omega)$\\
$\omega_q,\om,\mu$&Free conductor law, its image, normalized physical hole law\\
$\Zs_{n,k},\D_{n,\ell},\I_{n,\ell}$&Principal-minor sum, discrete and continuous hole sums\\
$\mathcal F(d),\Phi(u)$&Optimal hole value and its probability normalization\\
$V,W_\tau,T$&Full potential, interpolated field, bounded source\\
$P_\ell,\Delta_\ell$&Empirical probability and centered measure\\
$\mathcal C_\tau,\mathcal R_\tau$&Covariance form and right inverse modulo constants\\
\bottomrule
\end{tabular}
\end{center}
In the notation of \cite[Section 1]{Z19}, our $(t_i,x_i)$ are $(x_i,u_i)$.
The diagonal weight $b(t)$ of \cite[Section 11]{Z19} is $\chi(t)$
here. The letters $T$ and $\kappa$ denote a source and a density
factor, not the tridiagonal matrix and the decay rate of \cite{Z19}.
We reserve
$\sigma,N,b,\beta,L,\gamma$ for the conventions of \cite{Z16,Z18}.

\subsection*{Relation to earlier work}
Beckermann and Gryson \cite[Theorems 2.1 and 2.2]{BG} obtained the
exponential law for discrete Zolotarev numbers under separation
hypotheses. In combination with Moussa's minimax theorem \cite{M}
this gives the eigenvalue exponent where the hypotheses apply and
the comparison costs are subexponential, as explained in \cite{Z19}.
The logarithmic estimate in \cite[Theorem 1.2]{Z19} controls all
indices. For $\ph(t)=t$ and $\chi=1$, our result agrees with the
leading term of \cite[Theorem 1.1]{Z19} at $\alpha=1$. That theorem
gives a rate on compact bulk intervals for generalized Hilbert matrices.
Here we obtain the normalization independently in Section~10.1 for
general admissible grids at a fixed mass.
Slepian's analysis of discrete concentration \cite{Sl} is a precursor
of the commuting-matrix approach in \cite{Z19}. At bandwidth $1/4$
the precise identities in \cite[Section 10.3]{Z19} are
\[
 Q(\mathfrak B^2)=1-\frac{2}{\pi}L_1(\mathfrak B),\qquad
 S_{\id}(Q(\mathfrak B^2))=2L_3(\mathfrak B),\qquad 0<\mathfrak B<1,
\]
where $L_1,L_3$ are Slepian's action integrals and $Q$ is the
Hilbert mass function of \cite{Z19}.

Pushnitski and Treil \cite{PT} study the same class of weighted Cauchy
matrices at finite size and prove an involution for the spectral data
including projection weights. Bertola, Gekhtman and Szmigielski
\cite{BGS} study Cauchy biorthogonal polynomials and a two-matrix model
with two equilibrium measures. Our complementary minors give a single
set of integration variables with pair interaction $K_*$.
The coefficient problem is related to the constrained variational
principle for soliton determinants of Lax and Levermore \cite{LL}.
The continuous integral has the $O(2)$ interaction of
\cite[(2.21), (3.7)]{GM}. With matched field and domain, our integral
is $(2\pi)^\ell$ times the normalization in their (2.21).
We use \cite[Theorem 1.4]{BGunit} for the absolute unitary coefficients.
The loop calculation is related to expansions for interacting log gases
\cite{BGK}. We derive the particular estimates needed below. An error
$o(n^2)$ in a log partition function would not determine our prefactor.

For the $O(2)$ matrix model and related matrix integrals see also \cite{KKN,KMZ}.
Bertola, Katsevich and Tovbis \cite{BKT} obtain the exponential rate
of the singular values of finite Hilbert transforms on several
intervals by a Riemann--Hilbert analysis with theta functions.
Constrained equilibrium with saturated regions and hole--particle
duality are standard for discrete orthogonal polynomial ensembles
\cite{BKMM}. Baik and Liu \cite{BL} compare discrete and continuous
Toeplitz and Hankel determinants. For Toeplitz determinants on roots
of unity with a fixed positive analytic symbol, their Corollary~1.1
gives an exponentially small relative error as the excess of the
number of nodes over the matrix size tends to infinity.
For exponentially accurate quadrature see \cite{TW}.
A recent preprint \cite{HM} uses principal minors and a gas in
logarithmic coordinates to obtain a leading counting law for power
grids. We are not aware of an earlier relative asymptotic formula for
an individual eigenvalue at a fixed positive fraction of the matrix
size for the general class of weighted Cauchy matrices considered here.

\section{Equilibrium and the strict exterior inequality}
\begin{lemma}\label{eq}
\uses{(G), (F) and the constrained variational inequalities.}
For $v$ near $q$, $U_v=S_\ph(v)$ on $F_v$ and $U_v<S_\ph(v)$ elsewhere.
The function
\[
 \mathcal F(d)=\tfrac12(\E(1)-\E(\rho_{1-d}))
 =\eta_d(U_1)-\tfrac12\E(\eta_d)
\]
satisfies $\mathcal F'(d)=S_\ph(1-d)$ near $d_*$. Here $1$ denotes
Lebesgue density. On any closed neighborhood $\Omega\Subset(0,1)$ of
$F_q$, for nearby $d$, $\eta_d$ uniquely maximizes
$\xi(U_1)-\E(\xi)/2$ even among all positive measures of mass $d$
supported on $\Omega$.
\end{lemma}
\begin{proof}
In the coordinate $\log x$ the kernel equals
$4\sum_{j\ge0}e^{-(2j+1)|\log x-\log y|}/(2j+1)$.
Each term is positive definite by Fourier transformation, the first
strictly so. Truncation and passage to the limit give strict positivity
for finite-energy differences (cross terms are finite by Cauchy--Schwarz).
The grid bound gives $0\le K\le 2\log(C/|s-t|)$, hence continuous
potentials for bounded densities, also at zero by uniform integrability.
Existence follows by weak compactness and lower semicontinuity, with
boundary convention $K(0,t)=K(t,0)=0$ for $0\le t\le1$ if $\ph(0)=0$. Strict positivity gives uniqueness.
Moving mass between sets with room to add and remove gives a level
with $U_v$ at most that level where $\rho_v>0$ and at least that level
where $\rho_v<1$, almost everywhere. By (F) and continuity this gives
the asserted equality and the weak upper bound everywhere.

For $v'<v$ close to $v$, write $\zeta=\ph_*((\rho_v-\rho_{v'})\dd t)$.
On the support of $\zeta^+$ the difference potential is at most
$\Delta_c=S_\ph(v)-S_\ph(v')$, and on that of $\zeta^-$ it is at least
$\Delta_c$. Thus $0<\E(\zeta)\le(v-v')\Delta_c$. Extend the difference to
$\Re z>0$ by integrating $2\log|(z+y)/(z-y)|$ against $\zeta$.
Its sources lie in a compact positive interval with bounded densities.
It is continuous up to the boundary, zero there and at infinity, and
subharmonic off $\supp\zeta^+$. The complement of this compact subset of
the real axis in the half-plane is connected. The maximum principle
and its strict form give a strict upper bound $\Delta_c$ off $\supp\zeta^+$.
A fixed positive point outside $\ph(F_v)$ is outside $\ph(F_{v'})$
for $v'$ sufficiently close, hence outside $\supp\zeta^+$. This proves
strictness. At physical zero the potential vanishes.

Expanding around $\eta_d$ gives a linear term with potential $U_{1-d}$
and a nonpositive quadratic remainder, proving the unrestricted claim.
For two nearby masses the difference quotient of $\mathcal F$ lies
between their two levels by the same expansion in each direction.
Continuity of levels follows from weak continuity of the minimizers
and uniform convergence of potentials. Indeed competitors can be
adjusted to nearby masses by convex mixing with zero or one, and the
logarithmic diagonal tails are uniformly integrable. This proves the derivative.
\end{proof}

\begin{lemma}\label{analytic}
\uses{(G), (F), Lemma~\ref{eq}.}
Let $V=U_1\circ\ph^{-1}$, $W=V/d_*$ and
$\mu=\ph_*(\eta_{d_*}\dd t)/d_*$. On a sufficiently small
$\mathcal X=\ph(\Omega)$, $V$ is analytic and the density of $\mu$ is
$\kappa(x)\sqrt{(x-x_-)(x_+-x)}$ on its support, with $\kappa$
positive and analytic across the closed support. Equation~\eqref{omega}
gives the unconstrained equilibrium probability there in physical coordinates.
\end{lemma}
\begin{proof}
Subtract $-2\log|s-t|$ from $K$ for $t$ in an interior compact.
The remainder is jointly analytic there for $0\le s\le1$ by the divided
difference formula. The integrated logarithm is analytic in interior $t$.
Write $A=x_-^2$, $B=x_+^2$, $D(X)=\sqrt{(X-A)(B-X)}$.
Differentiating $W-K_*\mu=\mathrm{const}$ on the open support gives
$\PV\int_A^B \mu'(\sqrt Y)\dd Y/(X-Y)=-W'(\sqrt X)/2$,
where $\mu'$ denotes density. This follows by local subtraction at
the pole. For clarity, if $\PV\int \psi(Y)\dd Y/(X-Y)=G(X)$ and
$\psi(Y)=D(Y)h(Y)$ with $h\in C^\infty[A,B]$, then
\begin{equation}\label{inv}
 \int_A^B G(X)\frac{\dd X}{D(X)}=0,\qquad
 \psi(Y)=\frac{D(Y)}{\pi^2}\int_A^B
 \frac{G(X)-G(Y)}{X-Y}\frac{\dd X}{D(X)} .
\end{equation}
Indeed after affine rescaling to $[-1,1]$ the transform sends
$\sqrt{1-y^2}\,U_{j-1}(y)$ to $\pi T_j(x)$ for $j\ge1$,
where $T_j(\cos t)=\cos jt$, $U_{j-1}(\cos t)=\sin(jt)/\sin t$.
The arcsine principal value is zero by the tangent half-angle substitution.
The displayed transform and the inverse divided difference integral
for $T_j$ (equal to $\pi U_{j-1}$ before multiplying by the prefactor)
follow by the three-term recurrence starting with $j=1,2$.
The sine series of $\psi(\cos t)$ has rapidly decreasing coefficients
by smooth odd extension, justifying these identities by termwise
subtraction at interior poles. Conversely an analytic $G$ of zero
arcsine mean has an exponentially convergent cosine series, proving
sufficiency. Applying \eqref{inv} proves analyticity of the factor.
For \eqref{omega} the differentiated potential vanishes by the same
arcsine principal value. Continuity at the endpoints follows from
integrability against an inverse square root. Positivity of energy
then proves the last assertion.
\end{proof}

\subsection{Verification of the free interval hypothesis}
We give the details because using \eqref{inv} directly on an unknown
bounded density would assume regularity that still has to be proved.

\begin{lemma}\label{bounded}
\uses{A finite interval $[A,B]$, bounded $\psi$ and analytic $G$ near that interval.}
If the finite transform of $\psi$ equals $G$ in distributions on
$(A,B)$, then both conclusions of \eqref{inv} hold, with equality of
densities understood almost everywhere.
\end{lemma}
\begin{proof}
Rescale to $[-1,1]$. Write $m$ for the normalized arcsine mean of $G$.
The right side of \eqref{inv} defines a bounded function $\psi_0$
whose transform is $G-m$, by the analytic converse already proved.
The transform of $v=\psi-\psi_0$ is the constant $m$.
The finite transform is skew-adjoint on real $L^2$ by extension
by zero and restriction of the line transform with multiplier
$-i\pi\,\operatorname{sgn}\xi$. The multiplier follows by truncating
$1/x$ symmetrically and using the sine integral, with bounded truncated
multipliers, hence convergence in $L^2$ by Plancherel.
Testing against $\sqrt{1-x^2}\,U_{j-1}(x)$ gives
\[
 -\pi\int_{-1}^1 v(x)T_j(x)\dd x
 =m\int_{-1}^1\sqrt{1-x^2}\,U_{j-1}(x)\dd x=0,\qquad j\ge2.
\]
The last equality is sine orthogonality. Thus $v(x)\dd x$ equals
$(c_0+c_1x)\dd x/\sqrt{1-x^2}$: choose the constants to match moments
zero and one, then use polynomial density. Boundedness forces the
numerator to vanish at both ends. Hence $v=0$ and $m=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion}]
Fix $0<q<1$. Work throughout with the constrained optimizer, so no
existence or boundary regularity theorem for an unconstrained measure
at physical zero is required. Write $a_0=\ph(0)$, $a_1=\ph(1)$,
$\zeta=\ph_*(\rho_q\dd t)$ and $\xi=\ph_*((1-\rho_q)\dd t)$.
The compactness and variation argument at the start of Lemma~\ref{eq}
through the two almost everywhere inequalities uses only (G).
Let $c$ denote the resulting level.

\par\smallskip\noindent\textbf{The contact set.} 
The support of $\zeta$ is the entire physical interval. Indeed on any
interior gap $P=K_*\zeta$ is strictly convex, since
$\partial_x^2 K_*(x,y)=8xy/(x^2-y^2)^2>0$. At the two ends $P\le c$
by continuity, whereas $P\ge c$ throughout the gap. A terminal gap
is impossible because $P$ strictly decreases when moving away from
the support beyond either extreme point. Thus $P\le c$ everywhere
and $P=c$ on $\supp\xi$, with $c=S_\ph(q)>0$.
In an internal gap of $\supp\xi$, $P=V-K_*\xi$ is strictly concave,
contradicting $P\le c$ and equality at both ends.
Consequently $\supp\xi$ is a nondegenerate interval and $P<c$ at
every other interior point: a further equality point would give
the same strict concavity contradiction on the intervening interval.
This argument applies also to an exterior endpoint by continuity.
If $a_0=0$, then $P(0)=0$.

\par\smallskip\noindent\textbf{Exclusion of physical endpoints.} 
Near either positive endpoint $e$ the density of $\zeta$ is bounded.
For $e=a_0>0$ take $s\downarrow0$ and then $t\downarrow0$ in the
separation bound (G) to see $\ph'(0)>0$.
Extend $P$ to the right half-plane using the Green kernel in
Lemma~\ref{eq}. For $z=x+iy$, $x>0$, each kernel decreases as $|y|$
increases, and the real potential outside the physical interval is
strictly below $c$ by monotonicity. Hence $c-P$ is positive harmonic
off the physical slit. If $e$ belonged to $\supp\xi$, it would vanish
continuously along a whole adjacent subinterval on both faces of the
slit. Set $z=e+\epsilon_e w^2$ with $\epsilon_e=1$ at the right
endpoint and $-1$ at the left. In a small right half-disc in $w$,
the pullback is positive harmonic and zero on the diameter. Odd
reflection and the boundary point lemma give
$c-P(e+\epsilon_e r)\ge c_1\sqrt r$ for small $r>0$.
But the change of potential there is $O(r\log(1/r))$:
the smooth part and distant sources cost $O(r)$ and the local
logarithm costs at most $C\int_0^\delta\log(1+r/s)\dd s$.
This contradiction excludes both positive endpoints.

\par\smallskip\noindent\textbf{Strict interior bounds and soft edges.} 
Write $\supp\xi=[x_-,x_+]$ and let $m(x)$ be its bounded density.
Differentiating $K_*\xi=V-c$ distributionally on the open interval
gives the finite transform of $\psi(Y)=m(\sqrt Y)$ with
$G(X)=-V'(\sqrt X)/2$, as in Lemma~\ref{analytic}.
Equivalently, differentiate after the substitution $X=x^2$ using
$\log|x-y|=\log|X-Y|-\log(x+y)$ and then multiply by $2x$.
By Lemma~\ref{bounded}, \eqref{inv} applies. Since $G$ is strictly
increasing, its divided difference integral is strictly positive
even at either endpoint and analytic nearby. Thus $m$ has a positive
analytic square-root factor. In particular $\zeta$ has continuous
density $p_\zeta$ on the open interval. At any interior point $x$
the boundary point lemma in the upper half-disc gives
\[
 0<\partial_y(c-P)(x+i0)=2\pi p_\zeta(x).
\]
Indeed the singular derivative is the Poisson integral times $2\pi$,
while the reflected source contributes zero in the limit.
This proves $0<m(x)\ph'(\ph^{-1}(x))<1$ inside. Pullback preserves
both positive square-root factors.

\par\smallskip\noindent\textbf{Continuity as the mass varies.} 
The preceding arguments hold at each interior mass. The weak
continuity and uniform potential convergence argument in
Lemma~\ref{eq} uses only (G). Every limit of support points is a
contact point of the limiting potential and hence lies in the limiting
hole interval by strictness. Conversely every open neighborhood of a
point of that interval has positive limiting hole mass and must meet
the nearby supports. These two inclusions give convergence of both
endpoints, proving (F).
\end{proof}

\par\smallskip\noindent\textbf{Examples.} 
All the following grids satisfy (G). For the first two this follows
from upper and positive lower derivative bounds. For the powers use
$|s^j-t^j|\ge |s-t|\max(s,t)^{j-1}$.
For $\ph(t)=a_0+t$, $a_0\ge0$, direct integration gives
\[
 V''(x)=2\left(\frac1{x+a_0+1}-\frac1{x+a_0}
 -\frac1{x-a_0}-\frac1{a_0+1-x}\right)<0.
\]
For $\ph(t)=A_0e^{\delta t}$, $A_0,\delta>0$, let
$h(z)=\log\coth(z/2)=\operatorname{arsinh}(1/\sinh z)<1/\sinh z$
for $z>0$. Then $U_1'=2(h(\delta t)-h(\delta(1-t)))$ and
\[
 (\ph')^2 V''(\ph(t))=U_1''-\delta U_1'
 =2\delta\left(-\frac1{\sinh(\delta t)}-\frac1{\sinh(\delta(1-t))}
 -h(\delta t)+h(\delta(1-t))\right)<0 .
\]
For $\ph(t)=t^j$, $j\ge1$ integral, put $a_*=1/j$ and
$k_0(x)=K_*(x,1)$. Substitution $y=xz$ gives
\[
 V(x)=a_*x^{a_*}\int_0^{1/x} K_*(1,z)z^{a_*-1}\dd z,\qquad
 xV'=a_*(V-k_0),\qquad xV''=(a_*-1)V'-a_*k_0'.
\]
Since $V>0$, $V'>-a_* k_0/x$. The positive odd power series of
$k_0(x)=4\operatorname{artanh}x$ gives $xk_0'>k_0$ on $(0,1)$.
Consequently $xV''\le a_*((1-a_*)k_0/x-k_0')<0$.

\section{Complementary minors}
First suppose that $g=-2\log\chi\circ\ph^{-1}$ is analytic near
$[x_-,x_+]$. Outside that neighborhood we use only the polynomial
bounds in (W). Write $\Zs_{n,k}=[z^k]\det(I+z\Lambda_\chi\B_n\Lambda_\chi)$.
\begin{lemma}\label{dual}
\uses{Positive distinct nodes and positive weights for the identity, (G) for the estimates.}
For $\ell=n-k$,
\[
 \Zs_{n,k}=\det(\Lambda_\chi\B_n\Lambda_\chi)(4\pi^2)^{-\ell}\D_{n,\ell}(g),
\quad
 \D_{n,\ell}(g)=\sum_{|I|=\ell}
 \prod_{i\in I}\frac{v_i e^{g(x_i)}}{2x_i}
 \prod_{\substack{i<j\\i,j\in I}}\left(\frac{x_i-x_j}{x_i+x_j}\right)^2 ,
\]
where
\[
 d_i=2x_i\prod_{j\ne i}\frac{x_i+x_j}{|x_i-x_j|},\qquad
 v_i=4\pi^2 d_i^2/w_i.
\]
Uniformly on interior compact sets,
\begin{equation}\label{em}
 v_i=w_i\exp\{nU_1(t_i)+\mathfrak r(t_i)/n+O(n^{-3})\},
\quad
 \mathfrak r(t)=\frac{t^{-1}+(1-t)^{-1}-\mathfrak h_s(t,1)+\mathfrak h_s(t,0)}{12},
\end{equation}
with $\mathfrak h(t,s)=\log((\ph(t)+\ph(s))(t-s)/(\ph(t)-\ph(s)))$ continued
at equality. On the whole grid $\log v_i=nU_1(t_i)+O(\log n)$.
\end{lemma}
\begin{proof}
Divide each principal Cauchy determinant by the full one, using the
Cauchy product formula. Each missing index contributes $d_i^2/(2x_iw_i \chi(t_i)^2)$,
and each pair of missing indices requires the squared ratio in the sum
to correct double counting. For $t=t_i$,
\[
 \log d_i=\log\ph'(t)+\sum_j\mathfrak h(t,t_j)+(n-1)\log n
 -\log\Gamma(nt+1/2)-\log\Gamma(n(1-t)+1/2).
\]
Use midpoint summation with correction $-(\mathfrak h_s(t,1)-\mathfrak h_s(t,0))/(24n)$
and $\log\Gamma(y+1/2)=y\log y-y+\log(2\pi)/2-1/(24y)+O(y^{-3})$.
This gives $\log d_i=\log(w_i/(2\pi))+nU_1(t)/2+\mathfrak r(t)/(2n)+O(n^{-3})$.
For the rough estimate, off the central cell the derivative in $s$
of $K(t,s)$ is bounded by $C/|s-t|$ by (G), hence the summed midpoint
error is $O(\log n)$. The omitted cell contributes $O(\log n)$ after
multiplication by $n$. Both $x_i$ and $w_i$ have polynomial lower bounds.
\end{proof}

\section{Localization and replacement by integration}
All statements here allow $\ell=nd_*+O(1)$. For any sufficiently
small fixed closed interval neighborhood $\Omega$ as above define
\[
 \I_{n,\ell}(g)=\frac1{\ell!}\int_{\mathcal X^\ell}
 \prod_{i=1}^\ell e^{nV(y_i)+g(y_i)}\frac{\dd y_i}{2y_i}
 \prod_{i<j}\left(\frac{y_i-y_j}{y_i+y_j}\right)^2 .
\]
Choose $\Omega$ with $F_q\subset\operatorname{int}\Omega$ and with
$g$ analytic on a complex neighborhood of $\ph(\Omega)$ when applying
Lemma~\ref{quad}. The first parameter may be real. The next argument uses integer $n$.

\begin{lemma}\label{ld}
\uses{(G), (F), polynomial weight bounds, Lemmas~\ref{eq} and \ref{dual}.}
In the full discrete sum the contribution with any point outside
$\Omega$ is $O(e^{-cn})$ relative to the total. For the ideal weights
$w_i e^{nU_1(t_i)}$ on $\Omega$, the same conclusion holds on shrinking
$\Omega$ to a smaller fixed neighborhood, also for mixed labeled sums
in which any subset of coordinates has midpoint measure and the others
have Lebesgue measure in $t$. The factor $e^g$ may be retained.
\end{lemma}
\begin{proof}
\textbf{Uniform concentration.} 
Use labeled coordinates, assigning zero weight to collisions. In a
mixed sum each coordinate carries $\dd t$ or $n^{-1}\sum_i\delta_{t_i}$,
with factor $\ph'(t)e^{nU_1(t)+g(\ph(t))}/(2\ph(t))$.
For the full grid the difference in log weights from the leading
$nU_1$ is $O(\log n)$ per coordinate. The empirical measure
$\xi=n^{-1}\sum_i\delta_{t_i}$ of hole positions (using $t_i$ here
also for integration variables) lies outside any fixed weak neighborhood
of $\eta_{d_*}$ with probability at most $e^{-cn^2}$, uniformly in
the choice of coordinate types. Here are details.

Write $A_n$ for the log weight relative to the base product measure
and $\xi_n$ for a sequence of empirical measures converging weakly to
$\xi$. For each fixed $H>0$, restoring the truncated diagonals gives
\[
 \frac{A_n}{n^2}\le \xi_n(U_1)
 -\frac12\iint(K\wedge H)\dd\xi_n\dd\xi_n
 +\frac{\ell H}{2n^2}+O(\log n/n).
\]
Lower semicontinuity on the product space, followed by monotone
convergence as $H\to\infty$, gives only the upper bound
$\limsup A_n/n^2\le\xi(U_1)-\E(\xi)/2$.
This suffices: apply it to a subsequence of near-maximizers on the
closed complement of a weak neighborhood, extracting a weak limit.
Full-grid limits have density at most one by counting points in
intervals. In the mixed case limits are supported on $\Omega$.
Uniqueness in the respective classes and compactness give a strict
loss away from the optimizer. Base volumes and factorials cost at most
$O(n\log n)$ in the logarithm.

\par\smallskip\noindent\textbf{Lower bound for the total mass.} 
For the matching lower bound use the $\ell$ midpoint quantiles of
$\eta_{d_*}/d_*$. Consecutive gaps exceed $(1+c)/n$ since
$\|\eta_{d_*}\|_\infty<1$. Round discrete positions to the nearest
node and integrate continuous ones over intervals of radius $c' /n$
with $c'$ sufficiently small. All ordered gaps remain at least $c''/n$.
The normalized interaction of pairs of index distance $\le\eps n$
is bounded by $C n^{-1}\sum_{j\le\eps n}\log(Cn/j)$, tending to zero
with $\eps$. The remaining interaction converges by truncation.
The volume loss is $O(n\log n)$ in the logarithm. This proves concentration,
also when the endpoints of $\Omega$ vary by $O(1/n)$.

\par\smallskip\noindent\textbf{One exterior particle.} 
Condition now on all coordinates except one. With probability
$1-O(e^{-cn^2})$ the remaining measure $\xi'$ is weakly close to
$\eta_{d_*}$, since deletion changes bounded tests by $O(1/n)$.
On the exterior under consideration,
$U_1-K\xi'\le S_\ph(q)-3c$ for a sufficiently small neighborhood.
Otherwise a subsequence of points and measures contradicts the strict
gap by lower semicontinuity of the kernel integral.
For a continuous coordinate Jensen's inequality on a fixed interval
inside $F_q$ gives a denominator at least $e^{n(S_\ph(q)-c)}$:
the interval average of $K(t,s)$ is continuous in $s$ by the logarithmic
bound. For a discrete coordinate all other positions in the full grid
are nodes, but mixed models can contain arbitrarily close continuous
positions. We give the separate discrete lower bound next.
 
For a full grid take a closed nondegenerate interval $I\Subset\operatorname{int}F_q$.
There are at least $c_I n$ vacant nodes there by weak closeness and
$\sup\eta_{d_*}<1$. At any such node the contribution of neighbors
at distance $\le h$ is at most $C n^{-1}\sum_{j\le nh}\log(Cn/j)$.
Truncation thus gives $U_1-K\xi'\ge S_\ph(q)-c$ on vacant nodes.
\par\smallskip\noindent\textbf{Mixed coordinates.} 
Choose a slightly larger closed interval $I'$ in the open free interval
with $\eta_{d_*}(I')<|I|-2\delta$ for some $\delta>0$, using the
strict density bound. Weak closeness gives $\xi'(I')\le|I|-\delta$
by a continuous majorant. In a mixed model delete from the candidate nodes in $I$ every node
within $1/(3n)$ of another position. Each position removes at most
one node, and all positions doing so lie in $I'$ for large $n$.
Thus at least $n|I|-O(1)-n\xi'(I')\ge\delta n/2$ remain. For the singular tail, average
over these candidates. For each fixed other position the retained
nodes have spacing $1/n$ and distance at least $1/(3n)$, so its
sum of kernel values for distances $\le h$ is at most
$C\sum_{j\le nh+2}\log(Cn/j)$. Dividing by $n$ and averaging over
candidates gives $O_I(h\log(C/h)+\log n/n)$ after summing over
all other positions. The bounded truncated potential converges
uniformly on $I$ as the weak neighborhood shrinks. At least one
candidate therefore has singular tail no greater than this average.
First choose $h$ small, then a truncation high enough to agree with $K$
outside distance $h$, then the weak neighborhood, and finally $n$.
At this candidate the conditional weight gives the required lower bound up to polynomial
factors. The resulting conditional exterior probability is exponentially
small. Sum over coordinates.
\end{proof}

\begin{lemma}[Relative midpoint quadrature]\label{midpoint}
\uses{A rectangle of fixed height, an aligned mesh and the bounds below.}
Let $e_0<e_1$, $h>0$, $n\in\mathbb N$, $ne_0,ne_1\in\mathbb Z$.
Suppose $f$ is holomorphic near the closed rectangle
$[e_0,e_1]+i[-h,h]$, $f\ge0$ on $[e_0,e_1]$, and
$\mathcal J_f=\int_{e_0}^{e_1} f(x)\dd x\ge m_f>0$. For some $c>0$ assume
\[
 |f(z)|\le m_f e^{(2\pi h-c)n}\quad (|\Im z|=h),\qquad
 |f(z)|\le m_f e^{-cn}\quad (\Re z=e_0\text{ or }e_1)
\]
on the respective sides. Then
\[
 \left|\frac1n\sum_{j=ne_0}^{ne_1-1}f((j+1/2)/n)-\mathcal J_f\right|
 \le \left(2h+\frac{2(e_1-e_0)}{1-e^{-2\pi h}}\right)e^{-cn}\mathcal J_f .
\]
The estimate allows $f,m_f,e_0,e_1$ to depend on $n$.
\end{lemma}
\begin{proof}
Integrate $-\pi\tan(\pi nz)f(z)$ counterclockwise around the boundary
with factor $1/(2\pi i)$. Each midpoint contributes $f((j+1/2)/n)/n$.
Replacing the multiplier by $-i\pi$ on the upper half and $i\pi$ on
the lower half gives $\mathcal J_f$ by deforming the two paths to $[e_0,e_1]$.
On the horizontal sides the difference of multipliers has modulus at
most $2\pi e^{-2\pi nh}/(1-e^{-2\pi nh})$ by the exponential formula
for the tangent. On the vertical sides it is at most $\pi$, since
$\tan(\pi n(e_0+iy))=i\tanh(\pi ny)$ and likewise at $e_1$.
Multiplying by the respective total lengths $2(e_1-e_0)$ and $4h$,
dividing by $2\pi$ and using $m_f\le \mathcal J_f$ proves the bound.
\end{proof}

\begin{lemma}\label{quad}
\uses{(G), (F), (W), analyticity of $g$ near the physical support,
Lemmas~\ref{eq}, \ref{dual}, \ref{ld}, \ref{midpoint}.}
For fixed $g$ as above,
\[
 \log\D_{n,\ell}(g)=\log\I_{n,\ell}(g)+\eta_{d_*}(\mathfrak r)+o(1).
\]
The integral of $\mathfrak r$ is over the free interval only.
\end{lemma}
\begin{proof}
Localize, then use \eqref{em}. The remaining multiplier
$\exp(\xi(\mathfrak r)+O(n^{-2}))$ is bounded there and converges in probability
to $\exp(\eta_{d_*}(\mathfrak r))$ under the ideal law. It suffices to compare
the ideal grid and integral. Move endpoints to nearby multiples of
$1/n$, keeping the same grid nodes (at a midpoint boundary choose
outward). The continuous change costs exponentially little by
Lemma~\ref{ld} applied to an enclosing interval.

For one coordinate with others $s_j$ fixed the integrand in $t$ is
\[
 f(z)=\frac{\ph'(z)}{2\ph(z)}
 e^{nU_1(z)+g(\ph(z))}
 \prod_j\left(\frac{\ph(z)-\ph(s_j)}{\ph(z)+\ph(s_j)}\right)^2.
\]
Here $U_1$ denotes its analytic extension, available by Lemma~\ref{analytic}.
Choose a fixed thin rectangle above and below the interval so all
denominators and the divided differences of $\ph$ are nonzero.
For limiting remaining measure $\eta=\eta_{d_*}$, the log modulus
per $n$ without the bounded prefactor is
\[
 \Psi(z)=\Re U_1(z)+2\int\log\left|
 \frac{\ph(z)-\ph(s)}{\ph(z)+\ph(s)}\right|\eta(s)\dd s .
\]
At $z=t+iy$ all smooth real analytic contributions change by $O(y^2)$.
The singular term changes by at most $2\pi\|\eta\|_\infty |y|$,
by integrating $2y/((t-s)^2+y^2)$ first in $s$ over the line for $y>0$.
On the real axis $\Psi=U_q$. Thus at fixed sufficiently small height
$\pm h$, $\Psi\le S_\ph(q)+2\pi h-4c$, and on both vertical sides
$\Psi\le S_\ph(q)-4c$, decreasing $c>0$ if necessary.
These bounds with $3c$ hold for all sufficiently close remaining
measures by continuity on the horizontals and upper semicontinuity
on the sides (truncate the log from below). They include the moving
endpoints for large $n$.

Set $m_f=\exp(n(S_\ph(q)-c))$. The Jensen bound in
Lemma~\ref{ld} gives $\int f\ge m_f$ along the real interval.
The margin $3c$ absorbs the bounded prefactor for large $n$,
so Lemma~\ref{midpoint} gives relative error $O(e^{-cn})$ on the
good set, uniformly over the moving endpoints and remaining coordinates.
For bad remaining measures, each of the two full
mixed integrals loses a relative $O(e^{-c'n^2})$, by concentration
under its own law. More explicitly, let $A,B$ be the two normalizers
and $A_+,B_+$ their restrictions to the same good set of remaining
coordinates. Conditional comparison gives $A_+/B_+=1+O(e^{-cn})$.
Both $A_+/A$ and $B_+/B$ equal $1+O(e^{-c'n^2})$.
Multiplying these ratios gives relative error $O(e^{-c''n})$ per replacement.
Telescope through $\ell$ coordinates and change variables to physical
coordinates. This proves the formula.
\end{proof}

\section{The continuous model}
\begin{lemma}\label{path}
\uses{(G), (F), Lemmas~\ref{eq} and \ref{analytic}.}
On a sufficiently small closed interval $\mathcal X$ about $[x_-,x_+]$
the field $W=V/d_*$ has maximizing probability $\mu$ for
$\nu(W)-\E(\nu)/2$. Its density has a positive analytic square-root
factor extending positively throughout $\mathcal X$.
The effective field $W-K_*\mu$ equals $S_\ph(q)/d_*$ on the support
and is strictly smaller everywhere else on $\mathcal X$.
\end{lemma}
\begin{proof}
Scale the unrestricted hole problem of Lemma~\ref{eq} by $d_*$.
The effective field is $U_q\circ\ph^{-1}/d_*$, giving both assertions
about its level. Shrink the interval using Lemma~\ref{analytic}.
Lemma~\ref{quad} permits this fixed choice.
\end{proof}

\paragraph{Continuous assumptions (P).}
For the continuous estimates we allow any two real analytic fields
$W_0,W_1$ on a neighborhood of a compact interval
$\mathcal X\Subset(0,\infty)$. For $i=0,1$ assume that the maximizing
probability $\mu_i$ for $\nu(W_i)-\E(\nu)/2$ on $\mathcal X$, with
kernel $K_*$, has the same support $[x_-,x_+]\Subset\operatorname{int}\mathcal X$
and density $\kappa_i(x)\sqrt{(x-x_-)(x_+-x)}$ there.
Assume the factors $\kappa_i$ extend analytically and positively
across all of $\mathcal X$, and that $W_i-K_*\mu_i$ equals a constant
$c_i$ on the support, is at most $c_i$ throughout $\mathcal X$, and
is strictly smaller at both endpoints of $\mathcal X$.
For a real source $T$ assume a common bound on a fixed complex
neighborhood on which it is holomorphic.

For $0\le\tau\le1$ interpolate the fields, probabilities, factors and
levels linearly. The interpolated inequalities and positivity of
energy give the maximizing probability $\mu_\tau$ and optimal value
$f_\tau=\mu_\tau(W_\tau)-\E(\mu_\tau)/2$. The endpoint gaps are
uniform, and the factors stay uniformly away from zero in a common
complex neighborhood by compactness. Define $\om$ by \eqref{omega}
using just the two support endpoints. In the application take $W_0=W_1=W$
and $\mu_0=\mu_1=\mu$ by Lemma~\ref{path}. We retain the two-field
statement for the comparison in Lemma~\ref{source}. All estimates are uniform for $0\le\tau\le1$ and
such sources, in particular for bounded real linear combinations of
a fixed finite collection of analytic functions. Write
\[
 I_\ell[W_\tau;T]=\frac1{\ell!}\int_{\mathcal X^\ell}
 \prod_i e^{\ell W_\tau(y_i)+T(y_i)}\frac{\dd y_i}{2y_i}
 \prod_{i<j}\left(\frac{y_i-y_j}{y_i+y_j}\right)^2 .
\]
Use its probability law, $P_\ell=\ell^{-1}\sum_i\delta_{y_i}$,
$\Delta_\ell=P_\ell-\mu_\tau$, $X_f=\Delta_\ell(f)$.

\begin{lemma}\label{rough}
\uses{(P).}
For each fixed positive integer $j$ and smooth test $f$,
$\EE |X_f|^j\le C_j\|f\|_{C^1}^j(\log\ell/\ell)^{j/2}$ for $\ell\ge2$.
For deviations of fixed positive size the probability is $O(e^{-c\ell^2})$
for each fixed continuous test, also for compact families in the uniform norm.
\end{lemma}
\begin{proof}
In log coordinates truncate the series of Lemma~\ref{eq} to $0\le j<m$.
Call the kernel $K_m$ and the energy $\E_m$. Then
$K_m(0)=2\log m+O(1)$ in the difference variable,
$\|K_*-K_m\|_{L^1(\R)}=8\sum_{j\ge m}(2j+1)^{-2}=O(m^{-1})$
in that variable, and $\widehat K_m(\xi)\ge8/(1+\xi^2)$ with Fourier
phase $e^{-i\xi t}$. The reference densities in log coordinates are
uniformly bounded. For any probability $\nu$, expand at $\mu_\tau$ to get
\[
 \nu(W_\tau)-\tfrac12\E_m(\nu)
 \le f_\tau+C/m-\tfrac12\E_m(\nu-\mu_\tau).
\]
Indeed the linear term for the full potential is nonpositive, and
the omitted convolution against $\mu_\tau$ is uniformly $O(1/m)$.
With $m=\ell$ the off-diagonal interaction is bounded above in the
exponent by restoring the truncated diagonal at cost $O(\ell\log\ell)$.
For the labeled normalizer Jensen under $\mu_\tau^{\otimes\ell}$ gives
a lower bound $\exp(\ell^2 f_\tau-C\ell)$: the reference density relative
to $\dd y/(2y)$ is uniformly bounded above, the mean pair energy is finite
and the source costs $O(\ell)$. Consequently
\[
 \Pr\{\E_\ell(\Delta_\ell)>t^2\}
 \le\min(1,\exp(-\ell^2t^2/2+C\ell\log\ell)).
\]
Extend $f(e^u)$ off the log interval by constant continuation and a smooth
cutoff. Fourier Cauchy--Schwarz gives
$|X_f|\le C\|f\|_{C^1}\sqrt{\E_\ell(\Delta_\ell)}$ by the $H^1$ bound
on the extension. Integration of the tail split at
$C'\sqrt{\log\ell/\ell}$ proves the claim. Approximation by a finite
net of polynomials gives the continuous version. No full diagonal energy
of the empirical measure is used.
\end{proof}

\begin{lemma}\label{wall}
\uses{(P), Lemma~\ref{rough}.}
The marginal density of any labeled coordinate at either endpoint of
$\mathcal X$ is $O(e^{-c\ell})$. The integrated boundary terms have the
same bound with any uniformly bounded insertion.
\end{lemma}
\begin{proof}
Condition on the remaining measure $\nu=\ell^{-1}\sum_{i\ne1}\delta_{y_i}$.
The conditional density relative to $\dd y/(2y)$ is proportional to
$\exp(T+\ell(W_\tau-K_*\nu))$. Jensen under $\mu_\tau$ bounds the
denominator below by
\[
 \exp\{\ell c_\tau-\ell(\nu-\mu_\tau)(K_*\mu_\tau)-C\}.
\]
The continuous potentials $K_*\mu_\tau$ form a compact family.
At an endpoint $e$ truncate $K_*(e,\cdot)$ from above at a fixed height
larger than its maximum on the common support. For sufficiently small
deviations of these tests the denominator is at least $e^{\ell(c_\tau-d)-C}$
and the numerator at most $e^{\ell(c_\tau-3d)+C}$, by the gap.
For arbitrary configurations the ratio is at most $e^{C\ell}$ by
the same lower bound and nonnegativity. The exceptional set of remaining
coordinates has marginal probability $O(e^{-c\ell^2})$ by deletion and
Lemma~\ref{rough}. Averaging proves both claims.
\end{proof}

\section{The linearized equation}
Set
\[
 Q_h(x,y)=\frac{h(x)-h(y)}{x-y}-\frac{h(x)+h(y)}{x+y},\quad
 \Upsilon_\tau h=hW_\tau'+2\int Q_h(\cdot,y)\dd\mu_\tau(y),
\]
using the removable diagonal value. Write $Q_h(\xi,\zeta)$ for its
bilinear integral.
\begin{lemma}\label{right}
\uses{(P) and the finite transform identity \eqref{inv}.}
For analytic $f$ there is a linear choice $h=\mathcal R_\tau f$ such that
$\Upsilon_\tau h=f-\om(f)$ throughout $\mathcal X$.
For $\mathcal U_s=\{z:\dist(z,\mathcal X)<s\}$ and any $0<s'<s$ sufficiently
small, $\|h\|_{\mathcal U_{s'}}\le C_{s,s'}\|f\|_{\mathcal U_s}$ in supremum norm,
uniformly in $\tau$.
\end{lemma}
\begin{proof}
On the open support the differentiated equilibrium relation reduces
$\Upsilon_\tau h$ to $-4x\PV\int h(y)\dd\mu_\tau(y)/(x^2-y^2)$.
Use $A,B,D$ of Lemma~\ref{analytic} and
$G_f(X)=-(f(\sqrt X)-\om(f))/(4\sqrt X)$. Its arcsine mean vanishes by
\eqref{omega}. The transformed unknown is $h(y)\mu_\tau'(y)/(2y)$,
where again the prime on a measure denotes density. Thus
\[
 h(y)=\frac{2y\sqrt{(y+x_-)(x_++y)}}{\pi^2\kappa_\tau(y)}
 \int_A^B\frac{G_f(X)-G_f(y^2)}{X-y^2}\frac{\dd X}{D(X)} .
\]
For complex $y$ use $X-y^2=(\sqrt X-y)(\sqrt X+y)$ and the convexity
of $\mathcal U_{s'}$ to bound the divided difference by Cauchy's estimate.
The full $\Upsilon_\tau h$ is analytic and agrees on the open support,
so analytic continuation proves the identity everywhere needed.
We do not extend the principal value representation off the support.
\end{proof}

\begin{lemma}\label{loop}
\uses{(P), Lemmas~\ref{wall} and \ref{right}.}
Let $h=\mathcal R_\tau f_1$, $P=\prod_{i=2}^j X_{f_i}$ and
$P_i=\prod_{2\le l\le j,\,l\ne i}X_{f_l}$. For fixed $j\ge1$ and
uniformly bounded analytic tests on a common neighborhood,
\begin{align}
 \EE[X_{f_1}P]={}&-\EE[P Q_h(\Delta_\ell,\Delta_\ell)]
 -\ell^{-1}\EE[P P_\ell(hT')]\notag\\
 &-\ell^{-2}\sum_{i=2}^j\EE[P_i P_\ell(h f_i')]+O(e^{-c\ell}).
 \label{loops}
\end{align}
\end{lemma}
\begin{proof}
Transport $\mu_\tau$ by $x\mapsto x+\eps h(x)$ inside $\mathcal X$.
The derivative of the optimal functional vanishes, giving
$Q_h(\mu_\tau,\mu_\tau)+\mu_\tau(hW_\tau')=0$.
Divided differences are bounded, so differentiation is legitimate,
first for real tests and then by linearity.
Integrate the sum of coordinate derivatives of $h(y_i)P$ times the
joint density, dividing by $\ell^2$. Pairing the two derivatives for
each pair produces the off-diagonal $Q_h$. The derivative of $h$ and
that of $1/(2y_i)$ supply $h'(y_i)-h(y_i)/y_i$ on the diagonal.
The derivative of $P$ supplies $\ell^{-1}\sum_{l=2}^jP_l f_l'(y_i)$.
The original integrand is smooth at collisions and the outer boundaries
are covered by Lemma~\ref{wall}. Expand at $\mu_\tau$, cancel the
transport identity, and use $\Delta_\ell(1)=0$.
\end{proof}

\section{Moments on nested contours}
\begin{lemma}\label{mom}
\uses{(P), Lemmas~\ref{rough}, \ref{right}, \ref{loop}.}
For fixed $j$ the supremum $a_j(s)$ of
$|\EE\prod_{i=1}^j X_{f_i}|$ over holomorphic tests with $\|f_i\|_{\mathcal U_s}\le1$ is $O_s(\ell^{-j})$.
For $T=0$, $a_1(s)=O_s(\ell^{-2})$.
\end{lemma}
\begin{proof}
Set $a_0=1$, $a_{-1}=0$. For $0<s'<s$ choose two intermediate radii
$s'<s_1<s_2<s$. The inverse is bounded on $\mathcal U_{s_2}$.
On $\Gamma=\partial \mathcal U_{s_1}$ use $e_z(y)=(z-y)^{-1}$ and
\[
 Q_h(\Delta_\ell,\Delta_\ell)=
 \frac1{(2\pi i)^2}\int_\Gamma\int_\Gamma
 Q_h(z,w)X_{e_z}X_{e_w}\dd z\dd w .
\]
Both resolvents are bounded on $\mathcal U_{s'}$, and $Q_h$ is bounded on the
contours by the spare radius. Splitting $P_\ell=\mu_\tau+\Delta_\ell$
in \eqref{loops} gives, with all right-hand moments at $s'$,
\[
 a_j(s)\le C\{a_{j+1}+\ell^{-1}(a_j+a_{j-1})
 +\ell^{-2}(a_{j-1}+a_{j-2})+e^{-c\ell}\}.
\]
The $\ell^{-1}$ term disappears for $T=0$, and the $\ell^{-2}$ term
is absent for $j=1$. Put $u_\ell=(\log\ell/\ell)^{1/2}$.
For every fixed integer $v\ge0$ we claim
$a_j(s)\le C_{j,v,s}(\ell^{-j}+u_\ell^{j+v})$.
The initial bound follows by H\"older and Lemma~\ref{rough}.
For the induction use the preceding inequality with $s'=s/2$,
$\ell^{-1}\le u_\ell^2$ for large $\ell$, and the exact value of $a_0$.
Each error gains at least one power of $u_\ell$ and the pure inverse
powers are $O(\ell^{-j})$. Taking $v=j+1$ suffices. Only finitely many
radii and orders up to $2j+1$ are needed. Return to $j=1,T=0$ to
obtain the sharper mean.
\end{proof}

\section{Bounded sources and comparison of normalizations}
\begin{lemma}[Comparison of fields with common support]\label{source}
\uses{(P), Lemmas~\ref{loop} and \ref{mom}.}
For any pair of fields satisfying (P), with the fixed interaction
$K_*$ and reference measure $\dd x/(2x)$, the following hold.
The form $\C_\tau(f,g)=-\mu_\tau((\mathcal R_\tau f)g')$ is symmetric.
Uniformly for the indicated sources,
\begin{equation}\label{lap}
 \log\frac{I_\ell[W_\tau;T]}{I_\ell[W_\tau;0]}
 =\ell\mu_\tau(T)+\tfrac12\C_\tau(T,T)+O(\ell^{-1}).
\end{equation}
Moreover, for a constant $c_{10}$ independent of $\ell$,
\begin{equation}\label{transfer}
 \log\frac{I_\ell[W_1;0]}{I_\ell[W_0;0]}
 =\ell^2(f_1-f_0)+c_{10}+O(\ell^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
At zero source take $j=2$ in \eqref{loops}. The quadratic insertion
times $X_g$ is $O(\ell^{-3})$ by the double contour and Lemma~\ref{mom}.
Thus $\ell^2\EE X_fX_g=\C_\tau(f,g)+O(\ell^{-1})$, proving symmetry.
For source $vT$, $0\le v\le1$, the first equation gives
$\EE X_T=v\C_\tau(T,T)/\ell+O(\ell^{-2})$. Integration of
$\ell\EE P_\ell(T)$ in $v$ proves \eqref{lap} directly for real sources.

At zero source use the second moment estimate inside the double
contour for the first equation. For $h=\mathcal R_\tau f$ this yields
\[
 \ell^2\EE X_f=B_\tau(f)+O(\ell^{-1}),\quad
 B_\tau(f)=-\frac1{(2\pi i)^2}\int_\Gamma\int_\Gamma
 Q_h(z,w)\C_\tau(e_z,e_w)\dd z\dd w.
\]
The estimate for the resolvents uses smaller radii as in Lemma~\ref{mom}.
The explicit inverse gives continuity in $\tau$. With $\dot W=W_1-W_0$,
the derivative of the log integral is $\ell^2\EE P_\ell(\dot W)$.
Also $f_\tau'=\mu_\tau(\dot W)$ by bounding the increment between its
values at the two optimizers. Integrating gives \eqref{transfer} with
$c_{10}=\int_0^1 B_\tau(\dot W)\dd\tau$. In particular no term linear
in $\ell$ is introduced by the comparison.
\end{proof}

For the remainder of this section set $W_0=W_1=W=V/d_*$
and $\mu_0=\mu_1=\mu$ as in Lemma~\ref{path}.

\begin{lemma}\label{curv}
\uses{(G), (F), Lemmas~\ref{eq}, \ref{analytic}, \ref{right}, \ref{source}.}
Use $\C=\C_1$, $u_*=1/d_*$ and
$\Phi(u)=\sup_\nu\{u\nu(V)-\E(\nu)/2\}$ over probabilities on $\mathcal X$.
Near $u_*$,
\[
 \Phi(u)=u^2\mathcal F(1/u),\qquad
 \Phi'(u_*+t)=\mu(V)+t\C(V,V)+O(t^2),\qquad S_\ph'(q)>0 .
\]
\end{lemma}
\begin{proof}
Scaling the measure proves the first equality by Lemma~\ref{eq}.
Let $\mu^{[t]}$ in this proof alone denote the optimizer at $u_*+t$,
and $\zeta=\mu^{[t]}-\mu$. Opposing variational inequalities imply
$\E(\zeta)\le t\zeta(V)$. The Fourier estimate of Lemma~\ref{rough}
for the full kernel gives $|\zeta(f)|\le C\|f\|_{C^1}\sqrt{\E(\zeta)}$.
Thus $\sqrt{\E(\zeta)}=O(|t|)$, and the double contour gives
$Q_h(\zeta,\zeta)=O(t^2)$ for bounded analytic $h$ on a fixed neighborhood.
The same argument at nearby pairs gives continuity of optimizer
averages and $\Phi'(u_*+t)=\mu^{[t]}(V)$ by the two optimizer bounds.
Both supports are interior. Subtract their transport equations with
$h=\mathcal R_1 f$ to obtain
\[
 \zeta(f)=-t\mu^{[t]}(hV')-Q_h(\zeta,\zeta)=t\C(f,V)+O(t^2).
\]
This gives the derivative expansion by taking $f=V$. Since
$\mathcal F(d)=d^2\Phi(1/d)$, the second derivative at $d_*$ exists.
The chain rule now gives
$\C(V,V)=2\mathcal F-2d_*\mathcal F'+d_*^2\mathcal F''$ at $d_*$.
Hence $S_\ph$ is differentiable at $q$. For nearby $v$ the difference
$\rho_v-\rho_q$ has physical support in $\mathcal X$. Testing the
energy bound with the constant one there gives
$\E(\rho_v-\rho_q)\ge c(v-q)^2$. The opposing inequalities in
Lemma~\ref{eq} imply $S_\ph'(q)\ge c$.
\end{proof}

\begin{lemma}\label{align}
\uses{Lemmas~\ref{source}, \ref{curv} and Lemma~\ref{path}.}
Put $s_\ell=n-\ell/d_*$ and
$R_\ell^\ph=\log I_\ell[W;0]-\ell^2\Phi(u_*)$. For $|s_\ell|\le C$ with fixed $C$ and
$g$ real analytic on a neighborhood of $\mathcal X$,
\begin{align}
 \log\I_{n,\ell}(0)&=n^2\mathcal F(\ell/n)+R_\ell^\ph+O(\ell^{-1}),\label{align1}\\
 \log\frac{\I_{n,\ell}(g)}{\I_{n,\ell}(0)}
 &=\ell\mu(g)+s_\ell\C(g,V)+\tfrac12\C(g,g)+O(\ell^{-1}),\label{align2}
\end{align}
\end{lemma}
\begin{proof}
Use \eqref{lap} with $T=s_\ell V$ and $T=s_\ell V+g$.
Integration of the derivative estimate in Lemma~\ref{curv} expands
$\ell^2\Phi(u_*+s_\ell/\ell)=n^2\mathcal F(\ell/n)$ through the
quadratic term with error $O(\ell^{-1})$. This proves both relations.
\end{proof}

\section{Eigenvalues and consecutive coefficient ratios}
\begin{proposition}[Local geometric spacing]\label{equiv}
Let $\lambda_1\ge\cdots\ge\lambda_n>0$ depend on $n$, let
$k=k(n)$ with $k,n-k\to\infty$, and fix $0<\varrho<1$. Put
\[
 \Zs_{n,i}=[z^i]\prod_{l=1}^n(1+z\lambda_l),\qquad
 \mathfrak a_{n,i}=\Zs_{n,i}/\Zs_{n,i-1}\quad(1\le i\le n).
\]
\textup{(i)} Suppose $\lambda_{k+j}/\lambda_k\to\varrho^j$ for every fixed
integer $j$. Assume that for all sufficiently large $n$ both
$\lambda_k/\lambda_{k-j}$ and $\lambda_{k+j}/\lambda_k$ are bounded
by $\mathfrak b_j$ for $j\ge1$ whenever defined, with $\mathfrak b_j\ge0$ independent
of $n$ and $\sum_{j\ge1} \mathfrak b_j<\infty$. Then
$\mathfrak a_{n,k}/\lambda_k\to1$.

\smallskip\noindent
\textup{(ii)} If $\mathfrak a_{n,k+j}/\mathfrak a_{n,k}\to\varrho^j$
for every fixed integer $j$, then $\lambda_k/\mathfrak a_{n,k}\to1$.
No additional tail bound is needed in this direction.
\end{proposition}
\begin{proof}
\textup{(i)} Normalize the full polynomial as
\[
 P_n(w)=\frac{\prod_{i=1}^n(1+w\lambda_i/\lambda_k)}
 {(w/\lambda_k)^k\prod_{i=1}^k\lambda_i}
 =(1+w^{-1})\prod_{j=1}^{k-1}(1+A_j/w)
 \prod_{j=1}^{n-k}(1+B_jw),
\]
where $A_j=\lambda_k/\lambda_{k-j}$, $B_j=\lambda_{k+j}/\lambda_k$.
After extension by zero outside their ranges the two sequences
converge in $\ell^1$ to $(\varrho^j)_{j\ge1}$ by dominated convergence.
More explicitly, on $\varpi^{-1}\le|w|\le \varpi$, $\varpi>1$,
the absolute sum of all expanded terms involving any $j>m$ is bounded by
\[
 (1+\varpi)\exp\left(\varpi\sum_j(A_j+B_j)\right)\varpi\sum_{j>m}(A_j+B_j).
\]
This union bound counts every configuration, including arbitrarily
many simultaneous changes. Its limsup tends to zero as $m\to\infty$.
Thus $P_n$ tends locally uniformly on the punctured plane to
$(1+w^{-1})\prod_{j\ge1}(1+\varrho^j/w)(1+\varrho^jw)=P(w)$.
The identity $P(1/w)=wP(w)$ equates the coefficients at $0$ and $-1$,
both positive. Their finite ratio in that order is
$\Zs_{n,k}/(\lambda_k\Zs_{n,k-1})$. Cauchy's formula proves the claim.

\smallskip\noindent
\textup{(ii)} Set $z=w/\mathfrak a_{n,k}$ and divide by the term of degree $k$.
For fixed $j$ the Laurent coefficient at $j$ tends by multiplication
to $\varrho^{j(j+1)/2}$. The ratios $\mathfrak a_{n,i}$ are nonincreasing by
Newton's inequalities. On any fixed closed annulus choose a fixed
large $m$ so that beyond $\pm m$ the ratio of successive absolute
terms going outward is at most $1/2$ for all large $n$, by the two
fixed-shift limits and monotonicity. The tails are bounded by twice
the endpoint terms, whose limiting suprema tend to zero as $m$ grows.
The limit is therefore
\[
 \sum_{j\in\mathbb Z}\varrho^{j(j+1)/2}w^j
 =\prod_{j\ge1}(1-\varrho^j)(1+\varrho^jw)(1+\varrho^{j-1}/w)
\]
by the Jacobi triple product. On circles of radii
$\varrho<r_-<1<r_+<1/\varrho$ its winding numbers are $-1$ and zero,
respectively, by the factors. The same holds for the finite functions
by uniform convergence. Their pole at zero has order $k$, giving
$k-1$ and $k$ zeros inside the circles. These zeros have moduli
$\mathfrak a_{n,k}/\lambda_i$ in increasing order. Taking both radii arbitrarily
close to one proves the index assertion.
\end{proof}

Only part (ii) is used in the proof of Theorem~\ref{main}. Part (i)
and \eqref{transfer} are included for completeness.

\section{Absolute normalization and proof of Theorem~\ref{main}}
\subsection{Comparison with an ordinary unitary integral}
\begin{theorem}[Absolute normalization of the $O(2)$ gas]\label{cal}
\uses{The single-field case of (P), Lemma~\ref{mom},
Borot--Guionnet \cite[Theorem 1.4]{BGunit} and
Borot--Guionnet--Kozlowski \cite[Corollary 7.2]{BGK}.}
Let $\mathcal X\Subset(0,\infty)$ be a compact interval and let the fixed real analytic field $W$
satisfy \textup{(P)} with $W_0=W_1=W$, $\mu_0=\mu_1=\mu$.
Require in addition that $W-K_*\mu$ be strictly below its equilibrium
level at every point of $\mathcal X\setminus[x_-,x_+]$.
Set $f_W=\mu(W)-\E(\mu)/2$. For the integral of Section~5, with no
source, there is a constant $C_W$ independent of $\ell$ such that
\begin{equation}\label{absolute}
 \log I_\ell[W;0]=\ell^2 f_W+\ell\log(2\pi)
 -\tfrac1{12}\log\ell+C_W+O(\ell^{-1}).
\end{equation}
\end{theorem}
\begin{proof}
Write $H(x,y)=\log(x+y)$ locally in this proof and use the same letter
for its bilinear integral. Let
\[
 U(x)=2\int H(x,y)\dd\mu(y)-W(x),\qquad
 Z_{\rm u}=\int_{\mathcal X^\ell}
 e^{-\ell\sum_i U(y_i)}\prod_{i<j}(y_i-y_j)^2\prod_i\dd y_i .
\]
Both $Z_{\rm u}$ and $Z_{\rm c}=\ell! I_\ell[W;0]$ are labeled integrals.
The equilibrium probability for $Z_{\rm u}$ is $\mu$, since
\[
 2\int\log|x-y|\dd\mu(y)-U(x)=W(x)-(K_*\mu)(x).
\]
This is constant on the support and strictly smaller everywhere else
in $\mathcal X$ by hypothesis. The ordinary logarithmic energy
with negative log kernel is strictly positive on nonzero mass-zero
finite-energy differences, so the variational inequalities suffice.
For instance the regularization $-\frac12\log(s^2+\eps^2)$ gives the
quadratic form $\int_0^\infty e^{-\eps t}|\widehat\nu(t)|^2\dd t/t$
on mass-zero measures by integrating the cosine difference. Passing
to the limit proves the assertion. Denote the maximum of
$\iint\log|x-y|\dd\nu(x)\dd\nu(y)-\nu(U)$ by $f_{\rm u}$. Then
\begin{equation}\label{matchf}
 f_{\rm u}+H(\mu,\mu)=\mu(W)-\tfrac12\E(\mu)=f_W.
\end{equation}

\medskip\noindent\textbf{Exact change of measure.}
The factor $1/(2y_i)$ in the reference measure supplies exactly
the diagonal in $\prod_{i,j}(y_i+y_j)^{-1}$. Put
$Y_\ell=-\ell^2 H(\Delta_\ell,\Delta_\ell)$. For every real signed
mass-zero measure $\nu$ on $\mathcal X$,
\begin{equation}\label{frull}
 -H(\nu,\nu)=\int_0^\infty
 \left(\int e^{-tx}\dd\nu(x)\right)^2\frac{\dd t}{t}\ge0 .
\end{equation}
Indeed integrate $(e^{-t(x+y)}-e^{-t})/t$ first between finite cutoffs.
The constant drops out, and compactness away from zero gives uniform
convergence at both ends. In particular $Y_\ell\ge0$.
Expanding the centered quadratic form gives, with normalized expectations
under the two labeled laws,
\begin{equation}\label{RN}
 Z_{\rm c}=Z_{\rm u}e^{\ell^2 H(\mu,\mu)}\EE_{\rm u}e^{Y_\ell},
 \qquad
 \frac{\dd\mathbb P_{\rm c}}{\dd\mathbb P_{\rm u}}
 =\frac{e^{Y_\ell}}{\EE_{\rm u}e^{Y_\ell}} .
\end{equation}
All integrals are finite for fixed $\ell$. Jensen's inequality in the
second law gives
\[
 0\le\log\EE_{\rm u}e^{Y_\ell}
 =-\log\EE_{\rm c}e^{-Y_\ell}\le\EE_{\rm c}Y_\ell=O(1).
\]
For the last bound use the double Cauchy formula in Lemma~\ref{mom}
with $H$ in place of $Q_h$. The analytic logarithm exists on a product
neighborhood of $\mathcal X^2$, and
$\EE_{\rm c}[X_{e_z}X_{e_w}]=O(\ell^{-2})$ uniformly on the contours.
This uses only the zero-source moment estimate of Section~7.

\medskip\noindent\textbf{The unitary coefficients.}
In \cite[Theorem 1.4, (1.14)--(1.15)]{BGunit} take one interval
($g=0$), inverse temperature two and potential $U$ independent of
$\ell$. The factorial ratio on the left of (1.14) is one.
Hypotheses 1.1 and 1.3 there hold: the domain is compact, the
potential is real analytic across it, the effective inequality is
strict off the support, and (P) gives two soft edges
with positive analytic factor. The entropy coefficient vanishes,
the first potential correction is zero, and $\log\Gamma(1)=0$.
The linear coefficient is $\log(2\pi/e)$, while the power in (1.14) is
$\frac12+2(-3+1+1)/24=5/12$ in addition to $\ell$. Thus
\begin{equation}\label{unit}
 \log Z_{\rm u}=\ell^2 f_{\rm u}+\ell\log\ell+
 \ell\log(2\pi/e)+\tfrac5{12}\log\ell+C_{\rm u}+O(\ell^{-1}).
\end{equation}

\medskip\noindent\textbf{Convergence of the bounded remainder.}
A bounded error alone would not suffice for consecutive differences.
In \cite[(1.1)]{BGK} use two-body order, inverse temperature two and
\[
 \mathfrak T(x,y)=W(x)+W(y)-2\log(x+y).
\]
The exponent is half the sum over \emph{all} ordered pairs, giving
$Z_{\rm c}$ exactly. The analytic and compactness assumptions of
Hypotheses 2.1 and 5.1 there hold. On signed measures of mass zero,
(3.1) there is precisely $\E(\nu)$, strictly positive for nonzero
$\nu$ by the log-coordinate kernel series in the proof of
Lemma~\ref{eq}, which works on any compact positive interval. This gives Hypothesis 3.2 and uniqueness.
The strict exterior inequality gives Hypothesis 3.1,
and the positive analytic density factor in (P) gives off-criticality.
There is a single filling fraction, identically one.
Consequently \cite[Corollary 7.2]{BGK}, taken through order
$\ell^{-1}$, gives
\[
 \log Z_{\rm c}=\ell\log\ell+\gamma_*\log\ell
       +a_2\ell^2+a_1\ell+a_0+O(\ell^{-1})
\]
with fixed coefficients. By \eqref{matchf}, \eqref{RN}, the bounded
logarithmic correction and \eqref{unit}, necessarily
$a_2=f_W$, $a_1=\log(2\pi/e)$ and $\gamma_*=5/12$.
Finally subtract
$\log\ell!=\ell\log\ell-\ell+\tfrac12\log\ell+
\tfrac12\log(2\pi)+O(\ell^{-1})$.
This gives \eqref{absolute}, including $5/12-1/2=-1/12$.

\end{proof}

\paragraph{An independent check of convergence at the precision needed.}
For the spectral theorem, \eqref{absolute} with $o(1)$ instead of
$O(\ell^{-1})$ suffices. This weaker form also follows without
\cite[Corollary 7.2]{BGK}. In \eqref{frull} put
$Z_\ell(t)=\ell\Delta_\ell(e^{-t\,\cdot})$ so that
$Y_\ell=\int_0^\infty Z_\ell(t)^2\dd t/t$.
On a fixed complex neighborhood with $\Re z\ge a>0$,
$e^{-tz}-1=O(t)$ for $0<t\le1$ and $|e^{-tz}|\le e^{-at}$ for $t\ge1$.
Lemma~\ref{mom} for $j=2$ therefore bounds $\EE_{\rm c}Z_\ell(t)^2$
by $Ct^2$ and $Ce^{-2at}$, respectively. Both tails can be discarded
uniformly in $L^1$. On any compact subinterval of $(0,\infty)$ the
same lemma applied to $e^{-tz}-e^{-sz}$ gives
$\EE_{\rm c}|Z_\ell(t)-Z_\ell(s)|^2\le C|t-s|^2$.
Cauchy--Schwarz now gives uniform $L^1$ approximation by positive
Riemann sums. For each finite set of nodes, \eqref{lap} applied to
every real linear combination gives convergence of the joint
moment generating functions to those of a centered Gaussian vector,
hence convergence in distribution. Thus the expectation of the
exponential of the negative Riemann sum converges. Since $e^{-x}$
is 1-Lipschitz on $[0,\infty)$, $\EE_{\rm c}e^{-Y_\ell}$ converges
as well. Its limit is positive by the uniform Jensen bound above.
This proves convergence of the correction in \eqref{RN} and suffices
for the leading relative asymptotic. The unitary input \eqref{unit}
is still used in this argument.

\subsection{Consequences for neighboring coefficients}

\begin{lemma}\label{weight}
\uses{(P) at $\tau=1$, Lemmas~\ref{right}, \ref{loop}, \ref{source}.}
Take $W_0=W_1=W$, $\mu_0=\mu_1=\mu$ in (P) and $\C=\C_1$.
For analytic $g$,
\[
 \mu(g)-\C(g,W)=\om(g).
\]
\end{lemma}
\begin{proof}
Integrate $\Upsilon_1 h=g-\om(g)$ with $h=\mathcal R_1g$ against $\mu$.
The transport identity gives
\[
 \mu(g)-\om(g)=\mu(hW')+2Q_h(\mu,\mu)
 =-\mu(hW')=\C(g,W).
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Return to the grid. By Lemma~\ref{path}, $W=V/d_*$ satisfies
Theorem~\ref{cal}, and $f_W=\Phi(u_*)$. Hence by \eqref{absolute}
and the definition in Lemma~\ref{align},
\[
 R_{\ell+1}^\ph-R_\ell^\ph=\log(2\pi)+O(\ell^{-1}),\qquad
 \mu(g)-d_*^{-1}\C(g,V)=\om(g),
\]
where the second identity uses Lemma~\ref{weight} and bilinearity.
For $\ell=n-k=nd_*+O(1)$,
\begin{equation}\label{mid}
 n^2[\mathcal F((\ell+1)/n)-\mathcal F(\ell/n)]
 =nS_\ph((k-1/2)/n)+o(1).
\end{equation}
Indeed integrate the first-order expansion of $S_\ph$ at $q$ over
the mass interval. The linear part integrates exactly at the midpoint,
and the remainder is uniformly $o(1/n)$ there.
For the analytic local weight, subtract \eqref{align2} at consecutive
hole counts, keeping $n$ fixed. Since $s_{\ell+1}-s_\ell=-1/d_*$,
the increment is $\om(g)+o(1)$ by Lemma~\ref{weight}.
In the ratio of consecutive coefficients the correction
$\eta_{d_*}(\mathfrak r)$ in Lemma~\ref{quad} cancels. By
Lemma~\ref{dual}, \eqref{align1}, Theorem~\ref{cal} and \eqref{mid},
\[
 \log\frac{\Zs_{n,k}}{\Zs_{n,k-1}}
 =\log(4\pi^2)-nS_\ph((k-1/2)/n)
 -(R_{\ell+1}^\ph-R_\ell^\ph)-\om(g)+o(1).
\]
Since $\log(4\pi^2)-\log(2\pi)=\log(2\pi)$, we obtain
\[
 \log \mathfrak a_{n,k}=\log\frac{\Zs_{n,k}}{\Zs_{n,k-1}}
 =\log(2\pi)-nS_\ph((k-1/2)/n)-\om(g)+o(1).
\]
Here the sign of the weight term reverses because the denominator
has one more hole. The same calculation holds for every fixed shift
of $k$. Lemma~\ref{curv} gives the hypotheses of Proposition~\ref{equiv}\textup{(ii)}
with $\varrho=e^{-S_\ph'(q)}$. Since $-\om(g)=2\omega_q(\log\chi)$
this proves the formula in the locally analytic case.

Finally fix $\eps>0$. Approximate $\log\chi$ uniformly to within $\eps$
on a closed interior neighborhood of $F_q$ by a polynomial in $\ph(t)$.
With a smooth cutoff equal to one on a smaller neighborhood and zero
off the larger one, interpolate the logarithm with this polynomial
to obtain $\log\widetilde\chi$. The polynomial bounds at the ends persist
and $\|\log(\widetilde\chi/\chi)\|_\infty\le\eps$. For $A=\Lambda_\chi\B_n\Lambda_\chi$
and $\Lambda=\Lambda_{\widetilde\chi}\Lambda_\chi^{-1}$ the eigenvalues of $\Lambda A\Lambda$
are those of $A^{1/2}\Lambda^2 A^{1/2}$, bounded termwise between
$e^{-2\eps}\lambda_i(A)$ and $e^{2\eps}\lambda_i(A)$ by the min--max principle.
The predicted log prefactors differ by at most $2\eps$. Thus the
limsup of the absolute logarithmic error is at most $4\eps$.
Let $\eps$ decrease to zero. Every argument applies along any sequence
with $|k-qn|\le K_0$ for fixed bound $K_0$, proving the stated uniformity.
\end{proof}

\section{Numerical checks}
The computations below illustrate the formula and its assumptions.
They are not used in the proofs. The accompanying script
\texttt{check20.py} uses symmetric eigensolvers with $3n+40$ decimal
digits and evaluates the continuous expressions in double precision.

\paragraph{Diagonal weights.}
For $\ph(t)=t$, $q=1/2$, $k=n/2$, subtract $\log\la_k(H_{n,1})$
from $\log\la_k(\Lambda_\chi H_{n,1}\Lambda_\chi)$. The action cancels.
The last column is $\omega_q(\log\chi^2)$, evaluated by the cosine
substitution in $x^2$, with the Jacobian factor $1/x$.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$\chi(t)^2$ & $n=24$ & $n=48$ & $n=72$ & Limit\\\midrule
$e^{3t}$ &1.497383&1.517030&1.523659&1.537051\\
$1+5t^2$ &0.801225&0.812370&0.816182&0.823950\\
$1/t$ &0.833132&0.826169&0.823803&0.819030\\
$2+\sin(7t)$ &0.761823&0.756806&0.755392&0.752664\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Variance.}
For the identity grid, the first column of values uses
$-\mu((\mathcal R_1 V)V')$ from Lemma~\ref{right}, with the removable
diagonal evaluated by differentiation. The second uses
$2\mathcal F(d_*)-2d_*S_{\id}(q)-d_*^2S_{\id}'(q)$, with
$\mathcal F(d_*)=2\log2-\int_0^q S_{\id}(v)\dd v$ from direct
integration of $\E(1)$ and Lemma~\ref{eq}. We use the actions of
\cite[Section 4]{Z19}. Doubling the cosine mesh from 256 to 512
leaves all displayed digits unchanged.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
$q$ & Inverse operator & Energy derivative\\\midrule
$1/4$&0.48465638&0.48465638\\
$1/2$&0.17098144&0.17098144\\
$3/4$&0.03603483&0.03603483\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{A two-interval comparison outside (G).}
For a reproducible test use $\log\ph(t)=t+8\,\mathbf1_{\{t>1/2\}}$
with even $n$ and $w_i=x_i/n$. The log-coordinate image is
$[0,1/2]\cup(8.5,9]$. The limiting grid measure has support
$[0,1/2]\cup[8.5,9]$, with unit density on both components.
At $q=1/2$ reflection about $9/2$
and uniqueness split both masses equally. The occupied support fills
both intervals: any gap between occupied points contradicts strict
convexity of the potential on the gap wherever available points are
missing from the support, and the outermost gaps are excluded by
monotonicity. The full potential is strictly concave within each
interval. Indeed for $k(u)=2\log\coth(|u|/2)$ the same-interval
contribution has second derivative
$-2/\sinh s-2/\sinh(1/2-s)$ at distance $s$ from its left end.
The other interval contributes at most $\sup_{u\ge8}k''(u)/2<1$.
Thus the gap argument for holes gives one hole interval on each
component. The variational inequalities used here follow by the
same mass transfer as in Lemma~\ref{eq} on the union of the intervals.

For $i=n/2$, put $g_j=\log(\la_j(\B_n)/\la_{j+1}(\B_n))$.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & $g_{i-1}$ & $g_i$ & $g_{i+1}$\\\midrule
24&0.057772&5.774122&0.057696\\
48&0.057751&5.779409&0.057714\\
72&0.057745&5.780385&0.057720\\
\bottomrule
\end{tabular}
\end{center}
Under Theorem~\ref{main} these three gaps would have a common limit
$S_\ph'(q)$. The visible alternation for this different grid is a
finite-size observation. It does not prove nonconvergence.

\paragraph{Use of AI.} 
OpenAI ChatGPT and Anthropic Claude were used extensively in
developing and checking the mathematical arguments, drafting the
manuscript and preparing the numerical code.

\end{document}